\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Complex temperature and the poles of symmetric products}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Which singularities govern a thermal trace at complex temperature?
For ordinary bosonic symmetric products of a compact modular invariant
seed we determine every pole in the open unit fugacity disk.
The poles accumulate on every boundary arc. We give a uniform
angular count and a two-term asymptotic for the full disk.
Only light scalar states contribute to the leading density.
States of nonzero spin can enter one logarithmic order later.

The nearest poles give the upper exponential growth rate and the
distribution of Fisher zeros. At late times a shortest lattice vector
controls the large-copy limit. For integer times of order the logarithm
of the copy count, another contribution can dominate. We determine the
crossover under a trace condition, using maxima over short blocks where
cancellation is possible.

\end{abstract}

\section{Which singularity controls a thermal trace?}
At real temperature the two familiar branches come from the two
coordinate axes~\cite{keller}. At complex temperature the shortest
direction can be oblique. At growing times even the nearest pole
need not predict the size of a coefficient.
\begin{statementblock}{Theorem}{law}{Canonical growth}

For the ordinary bosonic symmetric product of a compact modular invariant seed as specified below, fix a complex inverse temperature \(2\pi w\) with \(\operatorname{Re}w>0\). If \(c\) is the common central charge of the seed, then

\[ \limsup_{N\to\infty}\frac{\log |Z_N(iw,-iw)|}{N}
 =\frac{\pi c}{6}
 \max_{\gcd(p,q)=1}\operatorname{Re}\frac{w}{p^2+q^2w^2}.\]

The limit exists wherever a single distinct function wins.

\end{statementblock}

\subsection{One pole family, two ways to count}
A level of spin $\ell$ can contribute a regular polygon of $j$
poles only if $j$ divides $\ell$. Each row below shows the possible
polygon sizes for one direction with positive growth.
\[
\begin{array}{c|ccccccc}
 \text{spin} \backslash j &1&2&3&4&5&6&\cdots\\ \hline
 0 & \bullet &\bullet &\bullet &\bullet &\bullet &\bullet &\cdots\\
 1 & \bullet &&&&&&\\
 6 & \bullet &\bullet &\bullet &&&\bullet &
\end{array}
\]
Near the unit circle, polygons of size $j$ contribute in proportion
to $1/j$ at leading order for fixed $j$. Only the scalar row can
sum a full harmonic series. Section~\ref{sec:2} shows how to recover
the spin contribution one order further.

We separate the fixed-temperature question, including its relation to
partition function zeros~\cite{mw}, from the moving-time question
studied in related forms in~\cite{dy,cap}. Poles from excited states
already occur in the spin example of Eberhardt~\cite{ebe}.
We give the list with multiplicities for the bosonic hypotheses below.
We use neither time averaging nor an assumption of chaotic dynamics.

\section{The experiment}\label{sec:1}

Take equal left and right central charges \(c>0\), a unique vacuum and discrete levels \(s=(h,\bar h)\ge0\) of integer spin \(h-\bar h\) with positive integer degeneracies \(d_s\). Assume a positive gap above the vacuum and convergence of

\[ Z(\tau,\sigma)=\sum_s d_s
 e^{2\pi i[(h-c/24)\tau-(\bar h-c/24)\sigma]}\]

for \(\operatorname{Im}\tau>0>\operatorname{Im}\sigma\). Assume invariance under simultaneous fractional linear substitution by \(\mathrm{SL}_2(\mathbb Z)\). Invariance on \(\sigma=\bar\tau\) suffices by analytic uniqueness in the two complexified real coordinates of \(\tau\). Write \(Z_N\) for the partition function of the ordinary symmetric orbifold of \(N\) copies, with \(Z_0=1\). The only additional input is the Hecke formula in \href{https://arxiv.org/pdf/1101.4937\#page=7}{Keller, equations (2.4)-(2.5)}:

\[ \Xi(u)=\sum_{N\ge0}u^N Z_N
       =\exp\left(\sum_{L\ge1}\frac{u^L}L
         \sum_{\Lambda:\,[\mathbb Z^2:\Lambda]=L} Z_\Lambda\right).
                                                               \tag{1}\]

For a positively oriented basis \((a,b),(q,p)\) of \(\Lambda\) evaluate the seed at \(((a\tau+b)/(q\tau+p),(a\sigma+b)/(q\sigma+p))\). Changing basis is an allowed modular transformation. Taking \((L/d,b),(0,d)\) for \(d\mid L\), \(0\le b<d\) gives the cited terms. We can equally take (1) as the definition. No holomorphic factorization is required.

An inverse temperature \(2\pi w\) means \(\tau=iw,\sigma=-iw\). Increasing \(\operatorname{Im}w\) adds real time in units of \(2\pi\). The spectral form factor is \(|Z_N(iw,-iw)|^2\), optionally divided by its value at the same temperature and zero time.

\section{Full divisor inside the fugacity disk}\label{sec:2}

Use every primitive row \(v=(q,p)\) modulo overall sign. Complete it by a top row \((a,b)\) of determinant one and write \(g_v z=(az+b)/(qz+p)\). Put

\[ B_{v,s}=2\pi i[(h-c/24)g_v\tau-(\bar h-c/24)g_v\sigma].\]

On \(|u|<1\) the formal series (1) has a meromorphic continuation without zeros. Its poles, with multiplicities added on coincidences, are precisely

\[                u^j e^{B_{v,s}/j}=1,
     \quad j\ge1,\quad j\mid(h-\bar h),
     \qquad\text{multiplicity }d_s .                           \tag{2}\]

A different completion of \(v\) changes \(B\) by an integer multiple of \(2\pi i(h-\bar h)\) and leaves (2) unchanged. The assertion is locally uniform also in the two temperature variables.

\textbf{One short direction.} Fix compact temperature sets in their respective half-planes. For a lattice of index \(L\) take a shortest nonzero row \(r\), of Euclidean length \(\ell\). It extends to a lattice basis, since it is primitive within the lattice. Also \(\ell^2=O(L)\) by taking two integer points in one coset in a sufficiently large square. The transformed heights are

\[ \frac{L|\operatorname{Im} z|}{|r_1 z+r_2|^2}\asymp L/\ell^2
              \quad (z=\tau,\sigma).\]

Hence \(|Z_\Lambda|\le C\exp(CL/\ell^2)\) by absolute convergence after removing the vacuum factor. With only \(\sum_{d\mid L}d\le L^2\) lattices, the contribution to \(\log\Xi\) of \(\ell>R\) is analytic on any prescribed \(|u|\le\rho<1\) once \(R\) is sufficiently large. For \(L>R^2\) two independent rows of length at most \(R\) are impossible by their determinant. Thus there is exactly one short direction when such a row exists.

\textbf{Sum the shifts first.} In direction \(v\) let the intersection of the lattice with its line be generated by \(jv\). The lattices with this property and index \(L=j k\) have bases

\[           k(a,b)+l v,\quad jv,\quad 0\le l<j .\]

Indeed projection onto the first basis coordinate in the ambient basis \(((a,b),v)\) has image \(k\mathbb Z\), and the lift is defined modulo \(jv\). For \(j|v|\le R\) and \(L>R^2\) this is precisely the short direction. Summing over \(l\) kills every spin not divisible by \(j\). The contribution for a surviving state in the logarithm, extending the sum over \(k\) down to one, is

\[       d_s\sum_{k\ge1}\frac{(u^j e^{B_{v,s}/j})^k}{k}
             =-d_s\log(1-u^j e^{B_{v,s}/j}).\]

The finitely many small-index corrections are polynomials in the logarithm\textquotesingle s expansion. For fixed short rows only finitely many states can give poles in the prescribed disk. The remaining tail converges normally after omitting finitely many states, by the seed trace bound and uniform positive transformed heights for these fixed rows. No omitted long row supplies such a pole since \(\operatorname{Re}B_{v,s}/j^2\le C/(j|v|)^2\). Exponentiating gives the finite pole product times an analytic nonvanishing factor. The descriptions agree by uniqueness.

\subsection{Which states control the density of poles?}\label{which-states-control-the-density-of-poles}

\begin{statementblock}{Theorem}{density}{Angular density}

Fix the two temperature variables. Let \(P_\delta(I)\) count poles with multiplicity in \(|u|\le e^{-\delta}\) whose arguments belong to an arc \(I\) of angular length \(|I|\). As \(\delta\downarrow0\), uniformly in \(I\),

\[ P_\delta(I)=
 \frac{|I|}{2\pi}\frac{\log(1/\delta)}{4\delta}
 \sum_{s:\ h=\bar h<c/24} d_s(c-24h)+O(\delta^{-1}).\]

In particular the unit circle is a natural boundary even for meromorphic continuation. The vacuum makes the sum positive, so every open arc attracts infinitely many poles.

\end{statementblock}

For accumulation at rational angles in a spin model see \href{https://arxiv.org/pdf/2102.12355\#page=50}{Eberhardt, footnote 28}.

To see the source of the logarithm, put \(R=\delta^{-1/2}\). By (2) we need \(\operatorname{Re}B_{v,s}\ge(j/R)^2\). Both transformed heights are comparable to \(|v|^{-2}\), so positive real part forces \(h+\bar h\) bounded. Only finitely many states qualify by trace convergence. For nonzero spin only finitely many \(j\) divide the spin, each with \(O(R^2)\) rows and \(j\) roots per row.

For a scalar state every \(j\) is allowed. Write \(Q_z(v)=|qz+p|^2/|\operatorname{Im}z|\). Then

\[ \operatorname{Re}B_{v,s}=\frac{\pi(c-24h)}{12}
       \left(Q_\tau(v)^{-1}+Q_\sigma(v)^{-1}\right).\]

Only \(h<c/24\) contributes. Extend the expression to real rows. The region where it is at least one, including the origin by closure, has smooth radial boundary and area \(A=\pi^2(c-24h)/6\). Indeed the squared radius in each unit direction is the displayed expression there. Each reciprocal quadratic form integrates to \(2\pi\) on the circle because its unit ellipse has area \(\pi\) by determinant one.

For \(j\le CR\) count primitive rows modulo sign in the dilate by \(t=R/j\). There are none for larger \(j\) if \(C\) is large enough. The count in the dilate is

\[ \frac{A t^2}{2\zeta(2)}+O(t\log(2+t))
 =\frac{c-24h}{2}t^2+O(t\log(2+t)).\]

Indeed a boundary strip of unit width bounds the lattice point error by \(O(t+1)\). Apply Mobius inversion to nonzero rows at scales \(t/d\) for \(d\le Ct\), and divide by two for signs. The area terms use \(\sum_{d\ge1}\mu(d)/d^2=1/\zeta(2)\) with truncation cost \(O(t)\) after scaling. Each row contributes \(j|I|/(2\pi)+O(1)\) equally spaced roots in the arc before multiplication by \(d_s\). The errors sum to \(O(R^2)\) since \(\sum_{j\le CR}\log(2+R/j)=O(R)\) and \(\sum j^{-2}<\infty\). The main term uses \(\sum_{j\le CR}1/j=\log R+O(1)\), proving the count.

\subsection{Where does spin first appear?}\label{where-does-spin-first-appear}

\textbf{Two terms for the full circle.} The next term sees states of nonzero spin. To specify its coefficient, extend the real exponent to nonzero real rows by

\[ L_s(v)=\frac{\pi}{12}\left(
 \frac{c-24h}{Q_\tau(v)}+\frac{c-24\bar h}{Q_\sigma(v)}
 \right).\]

This equals \(\operatorname{Re}B_{v,s}\) on primitive rows. Retain only the finitely many levels with \(L_s\) positive somewhere. Let \(N_s(t)\) count primitive rows modulo sign with \(L_s(v)\ge t^{-2}\) and put

\[ a_s=\frac{\operatorname{area}\{v:L_s(v)\ge1\}}{2\zeta(2)},
 \qquad
 C_s=\int_0^\infty
 \frac{N_s(t)-a_s t^2\mathbf1_{t\ge1}}{t^3}\,dt.\]

Write \(\ell_s=|h-\bar h|\) and let \(\gamma_{\rm E}\) be Euler\textquotesingle s constant. With \(R=\delta^{-1/2}\) the total count is

\[ \begin{aligned}
 P_\delta([0,2\pi))={}&
 R^2\sum_{\ell_s=0} d_s
 \bigl[a_s(\log R+\gamma_{\rm E})+C_s\bigr]\\
 &+R^2\sum_{\ell_s>0}d_s a_s\sum_{j\mid\ell_s}\frac1j
 +O(R^{3/2}\log R).
 \end{aligned}\]

Indeed \(N_s(t)=a_s t^2+O_s(t\log(2+t))\) for \(t\ge1\) by the same primitive row estimate. The boundary still has finite length. Its radial function on unit directions is \(\sqrt{\max(0,L_s)}\), where \(L_s\) is real analytic with only finitely many zeros of finite order. At each zero the derivative of the radius on the positive side is at worst of inverse square root order. This proves convergence of \(C_s\) at infinity, and \(N_s\) vanishes near zero. For nonzero spin sum \(jN_s(R/j)\) over the divisors of \(\ell_s\) to get the stated term with error \(O_s(R\log R)\).

For zero spin take \(J=\lfloor\sqrt R\rfloor\), \(T=R/J\). Up to \(J\), the same estimate gives

\[ \sum_{j\le J}jN_s(R/j)=
 a_sR^2(\log J+\gamma_{\rm E})+O_s(R^2/J+RJ\log R).\]

Above \(J\) count the roots for each row first. A row with \(r=L_s(v)^{-1/2}\le T\) contributes

\[ \sum_{J<j\le R/r}j
 =\frac{(R/r)^2-J^2}{2}+O(R/r)
 =R^2\int_r^T\frac{dt}{t^3}+O(R/r).\]

The errors sum to \(O_s(RT)\) by grouping the radii in dyadic intervals and using \(N_s(t)=O_s(t^2)\). The integrals sum to

\[ R^2\int_0^T N_s(t)\frac{dt}{t^3}
 =R^2\left[a_s\log T+C_s+O_s\left(\frac{\log T}{T}\right)\right].\]

Since \(JT=R\), the two logarithms combine to give the formula.

\section{Canonical growth and Fisher zeros}\label{sec:3}

The closest poles come from the vacuum and \(j=1\). For each \(v\) the vacuum has strictly largest real exponent and positive real part, and division by \(j^2\) can only reduce that maximum. Put \(\gamma=\pi c/6\). On the thermal slice

\[ B_{v,0}=\gamma f_v(w),\quad f_v(w)=\frac{w}{p^2+q^2w^2},
 \quad U(w)=\gamma\max_v\operatorname{Re} f_v(w).             \tag{3}\]

Thus on the entire right half-plane,

\[     \limsup_{N\to\infty} N^{-1}\log|Z_N(iw,-iw)|=U(w).\]

This is the radius formula, valid even at ties. If just one distinct function wins, the limsup is a limit. A nonaxial direction and its reflection give the same function and a \textbf{double} leading pole. Each axis gives a simple one. Cauchy extraction after subtracting the principal part yields a nonzero constant times \(N^{m-1}e^{N B_{v,0}}(1+O(1/N))\) for pole order \(m\), uniformly on compact sets with a common unique winner. At ties between distinct functions one must sum the principal parts before taking a modulus.

In fact \(N^{-1}\log|Z_N|\) tends to \(U\) locally in \(L^1\) of area. The maxima are locally finite by the length estimate, and distinct functions tie on a set of area zero by real analyticity. The logarithms are subharmonic and locally bounded above after scaling, by the trace at real temperature or (1). By the standard subharmonic compactness theorem every subsequence admits a locally \(L^1\) convergent subsequence or escapes locally uniformly to minus infinity. The latter is impossible in a unique-winner region and the former must equal \(U\) almost everywhere. Consequently the Fisher zeros in the \(w\) plane, weighted by multiplicity and divided by \(N\), converge locally weakly to \(\Delta U/(2\pi)\) by testing the distributional Laplacian. On a smooth two-function interface the line density is \(\gamma|f'_v-f'_{v'}|/(2\pi)\) by integration by parts.

\textbf{Microscopic transition.} At \(w=1\) only the axes win and their poles coincide. Write \(A=e^{\gamma w}\), \(B=e^{\gamma/w}\). Locally \(\Xi=G(u,w)/((1-uA)(1-uB))\), where \(G\) is analytic and nonzero on a disk strictly larger than the critical circle, after shrinking the temperature neighborhood. Uniformly on compact sets of \(\xi\),

\[   \frac{Z_N(iw,-iw)}{Z_N(i,-i)}
     \longrightarrow \frac{\sinh(\gamma\xi)}{\gamma\xi},
                   \quad w=1+\xi/N .                          \tag{4}\]

Indeed the coefficient of order \(N-l\) of the reciprocal denominator is \(\sum_{r=0}^{N-l}A^rB^{N-l-r}\). Dividing by \(N e^{\gamma N}\) gives, for each fixed \(l\), the Riemann integral \(e^{-\gamma l}\int_0^1 e^{\gamma(2s-1)\xi}\,ds\). The Taylor coefficients of \(G\) give a summable geometric majorant and leave the nonzero factor \(G(e^{-\gamma},1)\). This proves (4) also at zero. The first zeros are at \(w=1\pm i\pi/(\gamma N)+o(1/N)\) by the argument principle. At the critical temperature the energy divided by \(N\) converges in law to the uniform distribution on \([-c/12,c/12]\), since (4) on imaginary arguments is its characteristic function in the stated units.

\section{A periodic late-time envelope from a shortest vector}\label{sec:4}

Let \(w=x+iy\), \(x>0\). For the lattice generated by \((1,0)\) and \((y,x)\) denote the shortest nonzero length by \(\ell(x,y)\). As \(|y|\to\infty\) at fixed \(x\),

\[ \frac{U(x+iy)}{\gamma}
   =\max\{x,\ x/(2\ell(x,y)^2)\}+O_x(|y|^{-2}).               \tag{5}\]

Indeed for \(q\ge1\) and \(p\ge0\) the real part in (3) is

\[ \frac{x}{2}\left(\frac1{q^2x^2+(p-q|y|)^2}
                 +\frac1{q^2x^2+(p+q|y|)^2}\right).             \tag{6}\]

The second term is uniformly negligible, the first is maximized by a shortest eligible row, and a shortest row is primitive. The omitted horizontal row has length one and gives at most \(x/2\) in the lattice expression, dominated by the actual axis \(x\). This proves (5). The leading envelope is periodic in \(y\) since integer shears leave the lattice unchanged. At large integer times and \(x<1/\sqrt2\), the limiting envelope in these units is \(1/(2x)\), while the zero-time value is \(1/x\). The normalized squared modulus has upper log rate \(2(U(x+iy)-U(x))\) per copy. These are partial revivals, not full returns.

For a second consequence hold \(y\) fixed modulo one in the late-time profile, then send \(x\) to zero. For rational \(y\) of denominator \(b\) the lattice term eventually equals \(1/(2b^2 x)\). For badly approximable irrational \(y\) it stays bounded, because \(|qy-p|\ge c_y/q\) implies \(\ell^2\ge\min(1,2c_y x)\). Conversely for irrational \(y\) with \(\inf_q q\|qy\|=0\), where \(\|\cdot\|\) denotes distance to an integer, take \(x=\|qy\|/q\) along good approximations. The term is then at least \(1/(4q\|qy\|)\) and is unbounded. No simultaneous limit of time and copy number is required.

\section{How late is the large-copy prediction valid?}\label{sec:5}

Take a fixed bosonic seed as above, with \(x\) in a compact subinterval of \((0,\infty)\). Let \(Y=1+|y|\). Fix a positive gap between the winning real exponent \(U\) and all distinct competing vacuum functions in (3), grouping reflections. There is a constant \(\epsilon>0\) depending on the seed, temperature range and gap such that

\[     N^{-1}\log |Z_N(iw,-iw)|=U(w)+o(1)
             \quad (Y\le\epsilon\log N) .                       \tag{7}\]

The error is uniform. The order of this time range is sharp even away from ties. We exhibit a fixed seed with a different rate along a sequence with \(y\) proportional to \(\log N\).

\subsection{The estimate which permits moving the time}\label{the-estimate-which-permits-moving-the-time}

Write \(H_L\) for the inner sum in (1), \(B\) for the winning complex vacuum exponent and \(m=1\) or \(2\) for its multiplicity. Uniformly in \(L\) we have, for positive constants \(C,b\),

\[      |H_L-m e^{LB}|\le C L^2
           \exp\{C Y+ L(U-b/Y^2)\}.                            \tag{8}\]

For \(L\ge Y\) choose a nonzero lattice row with \(|p|\le C\sqrt{LY}\) and \(|q|\le C\sqrt{L/Y}\). A rectangular pigeonhole argument gives one, and taking a primitive row in the lattice preserves the bounds. On completing it to a basis both transformed heights are at least a constant times \(1/Y\). Thus the absolute contribution relative to the vacuum magnitude is at most \(\exp(CY)\). Indeed the normalized excitation sum is bounded by that of the seed at equal heights of order \(1/Y\), which is at most this large by modular inversion. The nonvacuum part alone gains a further \(\exp(-b L/Y^2)\) if this row is a primitive winning direction in the ambient lattice. Such a direction has \(|q|=O(1)\) and \(|p|=O(Y)\) by (3) since \(U\ge\gamma x\), so both transformed heights are at least a constant times \(L/Y^2\). Use half the heights for the excitation gap and half for the trace bound.

For \(L>C_1Y\) there is precisely one lattice per winning primitive direction containing that row, by the basis enumeration with \(j=1\). The winning rows lie in distinct lattices by their determinant. Use them as the chosen rows there. Every other chosen row either loses the stipulated fixed gap or is a multiple with real exponent at most \(U/4\) per index. For \(L\le C_1Y\) the crude absolute estimate \(\exp(C L)\) per lattice suffices: in the triangular basis each height is at least \(x/L\) and at most \(Lx\), and one again uses the real trace. This proves (8).

Thus \(\Xi=(1-u e^B)^{-m}\exp R(u)\) with \(|R|+|R'|\le \exp(C'Y)\) on \(|u|\le\exp(-U+b/(2Y^2))\), decreasing \(b\) if necessary. This follows by summing (8) with the geometric margin. Write \(u_0=e^{-B}\). For a simple pole the principal coefficient is \(e^{NB+R(u_0)}\). For a double pole multiply it by \(N+1-u_0R'(u_0)\). The remaining contour costs at most

\[     \exp\{NU-bN/(2Y^2)+\exp(C''Y)\}\]

by Cauchy\textquotesingle s formula, absorbing polynomial factors. Taking \(\epsilon\) small makes \(\exp(C''Y)=o(N/Y^2)\) and \(\exp(C'Y)=o(N/Y^2)\). This proves (7).

\section{Exact crossover at integer times}\label{sec:6}

Let \(y\) run through positive integers and put

\[ D=2y,\quad G=\gamma/(2x),\quad a=\max(1,2x^2),
 \quad s_*=(2-a)G .\]

Take fixed \(0<x<1\). Then \(U=aG+O(D^{-2})\) by (3). Suppose \(\log N/D\to s>0\) finite. At these times the following \textbf{upper bound holds for every seed} in (1):

\[ \limsup N^{-1}\log |Z_N|\le F(s)=\max\{aG,2G-s\}.             \tag{9}\]

For \(s>s_*\) there is equality as a limit at every such sequence of copy numbers. For the other branch the sufficient input is a single seed value

\[ W_D= Z(ix/D,1-ix/D),\quad \log|W_D|=2GD+o(D).              \tag{10}\]

Under (10), for \(0<s<s_*\),

\[ \lim \max_{N\le n<N+D} n^{-1}\log |Z_n|=F(s).               \tag{11}\]

At \(s=s_*\) the same holds on replacing \(D\) in the window by \(\lceil\exp(C\sqrt{D\log D})\rceil\) for a sufficiently large constant. Thus even at the meeting point a block of \(N^{o(1)}\) copies suffices. The lower bound need not follow for the first coefficient of a block. All these traces use the \textbf{same} time throughout each block.

For example (10) holds for \(j(\tau)j(-\sigma)\) with \(c=24\). It also holds for diagonal character sums with unitary modular matrices \(S,T\), diagonal \(T\), one vacuum character of strictly leading exponent \(-c/24\) and \(S_{00}\ne0\). Indeed at \(it\) the character vector is \(e^{\pi c/(12t)}(S e_0+o(1))\) as \(t\downarrow0\) by inversion, in the convention \(\chi(-1/z)=S\chi(z)\). The second argument inserts \(T^{-1}\) in the conjugate trace. The leading overlap has modulus \(|(S^\dagger T^{-1} S)_{00}|=
|S_{00}|\) by the modular relation \(STS=T^{-1}ST^{-1}\) and unitarity. Indeed \(S^2\) commutes with \(T\), so \(S^\dagger T^{-1}S=(STS)^\dagger S^2=TST\). This check does not assume that the phases of the other covers are positive.

\subsection{Isolating one connected cover}\label{isolating-one-connected-cover}

Write \(H_L\) as above. In the triangular basis the two absolute heights equal \(Lx/d^2\). Positivity and inversion bound each summand by \(C e^{2GL}\) since \(x<1\). For any fixed sufficiently large \(K\), some \(\eta>0\) gives, for \(.95D\le L\le KD\),

\[ |H_L-\mathbf1_{L=D} W_D|
 \le C L^2\exp\{UL+(s_*-\eta)D\}.                            \tag{12}\]

Here is the geometric gap. In the lattice choose a nonzero row minimizing \(p^2+(y^2+x^2)q^2\). Its squared length in that metric is at most \((2/\sqrt3)L\sqrt{y^2+x^2}\). Indeed reduce a completing row along it to projection at most half its length. Minimality then forces perpendicular height at least \(\sqrt3/2\) times the shortest length. Write

\[ A_\pm=Lx/((p\mp qy)^2+q^2x^2).\]

The log trace divided by \(G\) costs at most \(x\sum_\pm\max(A_\pm,1/A_\pm)+O(1)\). For two heights below one use inversion of the positive real trace. For mixed heights decrease the larger to one in the normalized excitation sum before inversion, costing only a constant beyond this bound.

Two large heights cost at most \(UL/G+O(1)\) by (3). The sum of both inverse costs is at most \(1.16D\) eventually. In the mixed case the large height costs at most \(L/2\) unless \(|q|=1\) and \(p=\pm y\), by integrality (\(q=0\) gives equal heights). Both estimates leave a fixed margin below \(aL+(2-a)D\) for \(L\ge.95D\). For the exceptional row the mixed cost is at most \(L+(D^2+x^2)/L\), which leaves a margin for \(L\ge1.05D\). Closer to \(D\), a lattice containing \((1,y)\) also contains \((1,y-L)\), by its index. Use that row instead. Its denominators are \(L^2+x^2\) and \((D-L)^2+x^2\). For \(L\ne D\) the first costs \(L+O(1)\) and the second at most \(L/2+O(1)\) in this range. Reflection treats \((1,-y)\). At \(L=D\) both rows specify the same unique lattice, with triangular shift \(b=y\), giving (10). This proves (12).

\subsection{Controlling the tail including almost coincident poles}\label{controlling-the-tail-including-almost-coincident-poles}

Write \(B,m\) as in (8). For all large \(D\) the winning directions are either the axis or the reflected pair \((1,\pm y)\). The latter win even at \(2x^2=1\) by the positive second term in (6), with the axis only order \(D^{-2}\) behind. Except for this possible runner-up all other vacuum functions lose a fixed gap by the integer denominators. For \(L>KD\) the indicated rows have separate unique lattices. Every other lattice costs at most \(C\exp(UL-c_1 L)\) with \(c_1>0\) after increasing \(K\). Indeed the shortest row just used loses a fixed vacuum gap and the inverse costs add at most \(1.16GD\).

In the indicated lattices use the indicated row. Excited terms have loss per index from \(U\) at least \(b/D^2\) for fixed \(b>0\) by the seed gap, decreasing \(b\) also to cover the losing axis when necessary. The excitation sum at half heights costs at most \(C\exp(CD^2/L)\) by the real trace bound since both heights are at least \(c_2 L/D^2\). Consequently for \(L>KD\)

\[ |H_L-m e^{LB}|\le C L^2 e^{UL}
       \left(e^{-c_1L}+e^{CD/K-bL/(2D^2)}\right).            \tag{13}\]

Choose \(K\) so large that \(C/K<s_*/4\). On the disk of radius \(e^{-U+b/(4D^2)}\), the logarithm after removing the winning poles and the monomial \(W_D u^D/D\), and its derivative, then cost at most \(\exp((s_*-\eta')D)\) in absolute value, for some \(\eta'>0\). Use (12), (13) and \(2GL-UL\le .95s_*D\) below \(.95D\). Thus when

\[              |W_D| e^{-UD}\le N/D^4,\quad s\ge s_* ,        \tag{14}\]

the pole extraction of (7) applies with log errors \(o(N/D^2)\). This includes every \(s>s_*\). For \(s\le s_*\) an upper circle at \(e^{-F(s)-\epsilon}\) gives (9) since for \(L\le D\) the crude bound there is \(C L^2 e^{(s-\epsilon)L}\), and for larger \(L\) (12) and (13) give exponentially less than \(N\) in sum. Let \(\epsilon\) decrease to zero.

\subsection{Why cancellation cannot erase a block}\label{why-cancellation-cannot-erase-a-block}

Here is a coefficient test with no reality or positivity requirement. Let \(f(z)=\sum c_n z^n\) be analytic beyond \(|z|=e^{1/D}\), \(c_0=1\). Suppose

\[ zf'(z)=f(z)\left(\lambda z^D+\sum_{l\ge1} b_l z^l\right),
 \quad |\lambda|=N,\qquad
 \sum_l |b_l|e^{l/D}=o(N),\quad D=o(N).\]

Maximize \(|c_n|w_n\) for \(w_n=\exp(-|\lfloor(n-N)/D\rfloor|)\). A maximizer exists by analyticity. If \(n\ge N+D\), the recurrence at \(n\) gives \(n\le N/e+o(N)\), since \(w_n/w_{n-D}=1/e\) and the other weight ratios are at most \(e^{1+l/D}\). If \(n<N\) isolate \(\lambda c_n\) in the recurrence at \(n+D\). Now \(w_n/w_{n+D}=1/e\) and \(w_n/w_{n+D-l}\le e^{2+l/D}\). Thus \(N\le(N+D)/e+o(N)\), again impossible. The maximum lies in \([N,N+D)\) and is at least \(w_0\ge e^{-N/D-1}\). The block length is necessary in this lemma by \(f=\exp(Nz^D/D)\).

Take \(r=(N/|W_D|)^{1/D}\) and suppose (10). For \(s<s_*\) use \(f(z)=\Xi(rz)\), so \(-\log r\to 2G-s> aG\). The distinguished term has \(\lambda=W_D r^D\). The other coefficients meet the test. Up to \((1-\epsilon)D\) use the crude positive bound \(C L^2\exp((s+o(1))L)\) after scaling by \((r e^{1/D})^L\). From \((1-\epsilon)D\) to \(KD\) use (12), taking \(\epsilon\) small enough that \(\epsilon s_*<\eta/2\). Beyond \(KD\) use (13) and the winning term, increasing \(K\) if needed. The block bound proves (11).

At \(s=s_*\) only failure of (14) remains. Now \(\log r\le -U+4\log D/D\). In each indicated direction multiply \(\Xi\) by the factors \(1-u e^{B_{v,t}}\) of all states \(t\) with loss \(U-\operatorname{Re} B_{v,t}\le 20\log D/D\), repeated with degeneracy. Include the possible runner-up as above. The product \(P\) has degree \(J\le \exp(C\sqrt{D\log D})\). Indeed their dimensions are \(O(D\log D)\) by the height bound, and the number up to dimension \(M\) is \(O(\exp(C\sqrt M))\) by evaluating the seed at height \(1/\sqrt M\) and inverting.

Apply the test to \(f(z)=P(rz)\Xi(rz)\). Up to \(KD\) the new logarithmic derivative terms cost only \(J\exp(O_K(\log D))\), and the earlier bounds still give \(o(N)\). Above \(KD\) these subtractions remove exactly the selected states. The remaining tail satisfies (13) with \(b/(2D^2)\) replaced by \(10\log D/D\) by using half the loss. Thus the logarithm converges beyond the required circle and the scaled tail costs \(o(N)\). The sum of absolute coefficients of \(P(rz)\) is at most \((1+r e^U)^J=\exp(o(N))\). Some original scaled coefficient in \([N-J,N+D)\) must therefore have modulus \(\exp(-o(N))\) or larger. To obtain the stated forward window apply the same argument starting at \(N+J\), also allowing (14) there. This finishes the crossover proof.

For \(x>1\) the real-temperature bound in the triangular basis already separates \(d=1\) from every \(d\ge2\) uniformly at every time, since \(\max(x/4,1/x)<x\). The first lattice has its vacuum separated by the seed gap. Thus the rate is \(\gamma x\) uniformly without any time restriction. At \(x=1\) and integer times the proof of (12) and (13) still gives a tail with arbitrarily small positive exponential cost in \(D\) after choosing \(K\) large. For \(L\le KD\) use the crude \(C L^2 e^{\gamma L}\) bound. Pole extraction gives \(\gamma\) for every \(s>0\).

\section{Comparisons and limits}\label{sec:7}

The real temperature branches are already in \href{https://arxiv.org/abs/1101.4937}{Keller}. The Lee-Yang interpretation of the thermal transition has a strong precedent in \href{https://arxiv.org/abs/0712.0155}{Maloney and Witten}. \href{https://arxiv.org/abs/1611.04592}{Dyer and Gur-Ari} analyze the late-time problem including integrable examples. \href{https://arxiv.org/pdf/2411.08948\#page=26}{Caputa et al., section 6} use the Hecke expansion for the spectral form factor, including time averages at small copy counts. We ask about a joint limit without averaging over time. The results here concern the full pole list for independent chiral arguments, its complex thermal maximum for a general fixed seed and the resulting arithmetic profile. The bosonic assumptions exclude continuous spectra and signed indices. In the spin setting Eberhardt already identifies odd-winding poles and poles from light scalar states after (6.9). Our calculation does not justify continuation to an interacting string theory or identify a continuum limit of the causal order sum.

\section*{AI use declaration}
The author directed the research. OpenAI coding agents drafted the
text, compared prior work and developed all proofs, including the pole and zero calculations
in Sections~\ref{sec:2} and~\ref{sec:3} and the time estimates in
Sections~\ref{sec:4}--\ref{sec:6}. A separate AI reader examined the
central bosonic arguments.
There has been no external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{CCTT24}

\bibitem[CCTT24]{cap}
Pawel Caputa, Bowen Chen, Tadashi Takayanagi, and Takashi Tsuda.
\newblock {Thermal Pseudo-Entropy}.
\newblock arXiv:2411.08948, 2024.

\bibitem[DGA17]{dy}
Ethan Dyer and Guy Gur-Ari.
\newblock {2D CFT Partition Functions at Late Times}.
\newblock {\em Journal of High Energy Physics}, 08:075, 2017.
\newblock \href {https://doi.org/10.1007/JHEP08(2017)075} {\path{doi:10.1007/JHEP08(2017)075}}.

\bibitem[Ebe21]{ebe}
Lorenz Eberhardt.
\newblock {Summing over Geometries in String Theory}.
\newblock {\em Journal of High Energy Physics}, 05:233, 2021.
\newblock \href {https://doi.org/10.1007/JHEP05(2021)233} {\path{doi:10.1007/JHEP05(2021)233}}.

\bibitem[Kel11]{keller}
Christoph~A. Keller.
\newblock {Phase transitions in symmetric orbifold CFTs and universality}.
\newblock {\em Journal of High Energy Physics}, 03:114, 2011.
\newblock \href {https://doi.org/10.1007/JHEP03(2011)114} {\path{doi:10.1007/JHEP03(2011)114}}.

\bibitem[MW10]{mw}
Alexander Maloney and Edward Witten.
\newblock {Quantum Gravity Partition Functions in Three Dimensions}.
\newblock {\em Journal of High Energy Physics}, 02:029, 2010.
\newblock \href {https://doi.org/10.1007/JHEP02(2010)029} {\path{doi:10.1007/JHEP02(2010)029}}.

\end{thebibliography}
\end{document}